\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage{newpxtext}
\usepackage[english]{babel}
\usepackage[margin=27mm,headheight=15pt,headsep=16pt,footskip=29pt]{geometry}
\usepackage{amsmath,amsthm,mathtools,newpxmath,microtype,enumitem,booktabs,array,tikz-cd}
\usepackage{xcolor}
\usepackage{fancyhdr,xurl}
\usepackage[colorlinks=true,allcolors=teal!70!black,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={One equation over all subrings of a localised quadratic order},pdfauthor={Taoyu Zhu}}
\usepackage[font=small,labelfont=bf]{caption}
\definecolor{ink}{HTML}{164E54}
\setlist[enumerate]{label=\textup{(\roman*)},leftmargin=2em,topsep=4pt,itemsep=2pt}
\newtheorem{theorem}{Theorem}[section]

\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{definition}[theorem]{Definition}
\newtheorem{example}[theorem]{Example}
\newenvironment{restated}[1]{\par\medskip\noindent\textbf{Theorem~\ref{#1}.}\enspace\itshape}{\par\medskip}
\newcommand{\Q}{\mathbb Q}
\newcommand{\Z}{\mathbb Z}

\allowdisplaybreaks[2]
\title{\bfseries One equation over all subrings of a localised quadratic order}
\author{Taoyu Zhu$^{1,2}$\\[4pt]
\small $^{1}$ Biomedical Pioneering Innovation Center (BIOPIC), Peking University\\
\small $^{2}$ Ourproof}
\date{Research draft, 24 December 2026}
\begin{document}
\maketitle
\begin{abstract}
For a fixed quadratic field and finitely many rational primes,
four witnesses define rational tuples over every unital subring
of the corresponding ring of localised integers.
One polynomial suffices for all these subrings.
On an elliptic curve of stable positive rank we require
reduction to the identity at two primes to eliminate torsion
differences between conjugates.
Using the specified representation of computably enumerable
sets, we obtain eight witnesses with ordinary integer witnesses
on every affirmative input.
\end{abstract}
\section*{AI Disclosure}
The author proposed studying Diophantine problems in few variables and supplied the earlier manuscripts.
OpenAI's Codex agents developed the arguments, wrote this draft and tested finite examples.
The proofs have not undergone external peer review or formal verification.
\tableofcontents
\clearpage
\section{Introduction}

Davis, Putnam, Robinson and Matiyasevich~\cite{DPR,Mat}
established the representation theorem over the integers.
Sun~\cite{SunQuad} studied small numbers of witnesses over
quadratic integer rings. The mixed representation of Sun and
Xie~\cite{SX} enters here through the finite localisation
theorem in~\cite{Full56}. The rationality assertion uses
Zywina's rank stability theorem~\cite{Zywina78} and is
independent of that representation.

\begin{definition}
For a finite set \(S\) of rational primes put
\(R_S=\Z[S^{-1}]\). For a number field \(F\),
\(\mathcal O_F[S^{-1}]\) is obtained from its ring of
integers by inverting those primes. A witness means a
variable quantified over the chosen unital subring \(R\).
\end{definition}

\begin{restated}{th:fields78}
Let \(F\) be any quadratic field and \(S\) any finite set of
rational primes, possibly empty. Put \(R_S=\Z[S^{-1}]\).
\begin{enumerate}
\item For each \(m\ge1\) an effective integer polynomial with
\(m\) free arguments and four witnesses defines
\((R\cap\Q)^m\) in \(R^m\), simultaneously for all unital
subrings \(R\subseteq\mathcal O_F[S^{-1}]\).
Rational inputs admit witnesses in \(R\cap\Q\).
\item Using Theorem~315.3 of~\cite{Full56}, for every computably
enumerable \(D\subseteq\mathbb N\) one can effectively construct
one integer polynomial \(P(e,\mathbf x)\) with eight witnesses
such that
\[
 e\in D\quad\Longleftrightarrow\quad
 \exists\mathbf x\in R^8\quad P(e,\mathbf x)=0
 \qquad(e\in\mathbb N)
\]
simultaneously for all these \(R\). Positive instances have
ordinary integer witnesses.
\end{enumerate}
\end{restated}

For example take \(F=\Q(\sqrt5)\) and \(S=\{2,5,11\}\).
On \(y^2=x^3-25x\), doubling \((-4,6)\) gives abscissa
\((23/12)^2+8=1681/144\).

Doubling once more gives a point whose abscissa has poles
at both seven and thirty-one. As shown below the rank is
unchanged in the extension. Figure~\ref{fig:two78} explains
the use of two primes. The hypotheses put no restriction on
which of \(2,5,11\) are units of \(R\).
\begin{figure}[ht]
\centering
\begin{tikzcd}[column sep=1.4em]
 & {7\text{-primary}}\arrow[dr]&\\
 {P-\sigma P\text{ torsion}}\arrow[ur]\arrow[dr]&&{P=\sigma P}\\
 & {31\text{-primary}}\arrow[ur]&
\end{tikzcd}
\caption{Each reduction restricts the order of the same
torsion point. The two orders are coprime.}
\label{fig:two78}
\end{figure}
The first assertion tests rationality. If \(R\) contains
\(1/2\), that element passes the rationality test.
\section[Eight witnesses without a splitting condition]{One equation for all intermediate rings in a quadratic field}
\label{sec:fields78}

The choice between two equations in Theorem~427.1 of~\cite{Full56}
can be removed. The elliptic curve of Section~388 of~\cite{Full56}
need not have the same points over the two fields. Equality of
positive ranks suffices. We arrange that two points reduce to the
identity above two distinct rational primes. The difference between
either point and a conjugate is torsion, and reduction at the two
primes kills this difference.

\begin{theorem}\label{th:fields78}
Let \(F\) be any quadratic field and \(S\) any finite set of
rational primes, possibly empty. Put \(R_S=\Z[S^{-1}]\).
\begin{enumerate}
\item For each \(m\ge1\) an effective integer polynomial with
\(m\) free arguments and four witnesses defines
\((R\cap\Q)^m\) in \(R^m\), simultaneously for all unital
subrings \(R\subseteq\mathcal O_F[S^{-1}]\).
Rational inputs admit witnesses in \(R\cap\Q\).
\item Using Theorem~315.3 of~\cite{Full56}, for every computably
enumerable \(D\subseteq\mathbb N\) one can effectively construct
one integer polynomial \(P(e,\mathbf x)\) with eight witnesses
such that
\[
 e\in D\quad\Longleftrightarrow\quad
 \exists\mathbf x\in R^8\quad P(e,\mathbf x)=0
 \qquad(e\in\mathbb N)
\]
simultaneously for all these \(R\). Positive instances have
ordinary integer witnesses.
\end{enumerate}
\end{theorem}

In particular no information on the units of \(R\) is needed.
For imaginary quadratic fields the smaller count in
Theorem~414.1 of~\cite{Full56} already applies. The gain in the
real quadratic case is the single polynomial for all subrings,
including those with no inverted rational prime and those
inverting a nonsplit prime. The first assertion concerns
rationality, not integrality at the inverted primes.

\subsection{Descent at two primes}

We prove a more general transfer. Suppose that a rational
elliptic curve
\[
                E:\quad y^2=x^3+\alpha x+\beta,\qquad
                     \alpha,\beta\in\Z
\]
has positive rank over \(\Q\). Suppose each finite subfield \(L\)
of an algebraic extension \(K/\Q\) satisfies
\begin{equation}\label{eq:stable78}
                   \operatorname{rank} E(L)
                  =\operatorname{rank} E(\Q).
\end{equation}
Write \(A_S(K)\) for the union of \(\mathcal O_L[S^{-1}]\)
over those \(L\). We allow either of the following bounds.
\begin{enumerate}
\item The degree \([K:\Q]\) is at most a given \(d\).
\item The extension \(K\) is totally real and some given prime
\(l\) divides no ramification index over \(S\) in any finite
\(L\subseteq K\).
\end{enumerate}
We show that the two conclusions of Theorem~\ref{th:fields78}
hold with \(A_S(K)\) as ambient ring. The polynomials depend only
on \(E,S\), the chosen bound and the indicated input data.
The rank hypothesis is used for correctness. The construction
does not require an algorithm to test it for arbitrary \(K\).

Take two distinct primes \(q_1,q_2>3\) of good reduction for
the displayed equation outside \(S\).
If \(P\in E(L)\) reduces to the identity at every place above
both primes, then \(P\in E(\Q)\). Indeed the finitely generated
group \(E(L)/E(\Q)\) is finite by~\eqref{eq:stable78}.
In a normal closure of \(L\), for each embedding \(\sigma\)
of \(L\), the point \(P-\sigma P\) is therefore torsion.
It reduces to the identity above both primes. The reduction
kernel at residue characteristic \(q_i\) has only
\(q_i\)-primary torsion, since multiplication by an integer
prime to \(q_i\) is invertible in the formal group
\cite[Chapters IV and VII]{AEC}. Hence \(P=\sigma P\)
for all \(\sigma\). No unramifiedness at \(q_1,q_2\)
or rank bound over the normal closure was used.

For \(t\ne0\) the equation
\[
                 f(t)=t+\alpha t^3+\beta t^4=y_0^2
\]
gives the point \((1/t,y_0/t^2)\). If \(t\) has positive
order at all places above \(q_1,q_2\), the abscissa has a
pole there, so this point has the required reductions.
Thus every such \(t\in L\) for which \(f(t)\) is a square
in \(L\) is rational.

The forward lifting statement of Lemma~388.4 of~\cite{Full56}
continues to hold for \(T(P)=1/x(P)\) on this \(E\).
To see this, choose a nontorsion rational point and a common
multiple entering the prescribed formal neighbourhoods of
the identity. With \(z=-x/y\) we have
\[
              z^2=t/(1+\alpha t^2+\beta t^3).
\]
Consequently \(t\) is an integral power series in \(z^2\)
starting with \(z^2\), and negation sends \(z\) to \(-z\).
These are precisely the series properties used in the proof
of Lemma~388.4 of~\cite{Full56}. In particular at two we choose
\(16\mid b_0\) for \(t=b_0/a_0\) in lowest terms, and
the lift uses multipliers one modulo four. The same proof
works for coefficients in \(\Z[S'^{-1}]\) when the target
congruences are imposed only away from \(S'\subseteq S\).

\subsection{The four coordinates and the elimination}

For any tuple \(\mathbf b\) of a fixed length \(j\) in
\(A_S(K)\) and constant \(c>0\) we can effectively form an
integer polynomial \(M_0(\mathbf b)\), nonzero on those tuples
and divisible by \(q_1q_2\), with
\[
           \mu_S(M_0)>c\left(1+\sum_i h_0(b_i)\right)
\]
in the notation of Section~388 of~\cite{Full56}. Under the
degree bound use the product in the proof of
\cite[(1216)]{Full56}, including \(q_1q_2\) in the constant.
If \(S\) is empty, construct this multiplier with
\(S_*=\{2\}\) in that proof. The chosen primes exceed three,
and \(\mu_S(M_0)\ge\mu_{S_*}(M_0)\) for the integral multiplier
at these arguments. This keeps the nonvanishing argument at
a finite prime available. That proof bounds the mass itself. In the totally real case
take \(p=\prod_{\nu\in S}\nu\) and
\[
            M_0=\left(J\prod_i(1+p b_i^{2l})\right)^a ,
\]
where \(J>4p^j\) is a multiple of \(q_1q_2\) prime to \(p\).
At real places the factor dominates
\(\max(1,|b_i|)^{2l}\). At places above \(\nu\mid p\) it
dominates \(\nu^{-1}\max(1,|b_i|_\nu)^{2l}\) with the usual
normalisation, since a cancellation would require
\(l\mid e_{\mathfrak p}\).
The product formula proves the inequality for large \(a\).
In either case this also supplies the large-height translation
since \(h_0(M_0)\ge\mu_S(M_0)\).

Use the four-coordinate construction~\cite[(1131)]{Full56}
with the new \(f\) and this choice of multiplier. More
explicitly, for the first assertion use \(M=M_0(\mathbf z)\)
with \(c>3\), and put
\[
 a_1=1+MA,\quad b_1=MB,\quad t=b_1/a_1,\qquad
 v=t\left(\left(1+2\sum_{i=1}^m z_i t^i\right)^2+
                   \frac{4t^{m+1}C}{1+b_1}\right).
\]
The same \(D_0=a_1^{2m+3}(1+b_1)\) clears both \(t\)
and \(v\), so \(U=D_0^4 f(t)\) and \(V=4D_0^4 f(v)\)
are integer polynomials even for \(\beta\ne0\).
Take \(d=1,w=0,\mathcal L=0\) in~\cite[(1131)]{Full56},
with \(c_i=q_i\) in \(G\). Here and in the remaining
construction the letter \(d\) in that equation is a
denominator, independent of the degree bound.

As in that proof \(B\ne0\), since otherwise \(G(A)=0\)
would give a pole outside \(S\). Both \(a_1\) and \(1+b_1\)
are units above \(q_1,q_2\). At all these places \(t\)
has positive order, \(v/t\) reduces to one, and \(V/U\)
reduces to four. Thus \(UV(U-V)\ne0\), and the quartic
forces both \(U,V\) to be squares in \(L\).
Descent at the two primes makes \(t,v\) rational.
For the digit argument pass to the normal closure of \(L\).
The mass and the heights are unchanged. Since \(t\) is
rational, every conjugate has the same local congruence
for \(v/t\) at every prime outside \(S\) of positive
order on \(t\). Subtracting as in Section~388 of~\cite{Full56}
gives
\[
       \sum_i (z_i-\sigma z_i)t^{i-1}
                     \equiv0\pmod{t^m}
\]
at all those places. Each prime outside \(S\) dividing \(M\)
contributes at least its order on \(M\) to that of \(t\).
A nonzero first difference would therefore have height
at least \(\mu_S(M)>\log2+2h_0(z_1)\). Successive division
by \(t\) proves rationality of every digit.

Conversely \(R\cap\Q=\Z[S'^{-1}]\) for a subset \(S'\)
of \(S\), by B\'ezout applied to reduced fractions.
Apply the forward construction of Section~388 of~\cite{Full56}
over this smaller ring. Namely choose \(t=b_0/a_0\) with
\(b_0\) divisible by the numerator of \(M\) and by sixteen,
and lift the second point at the primes of \(b_0\) outside
\(S'\). The scale of \(a_1,b_1\) can then be chosen as there
to make \(G(A)\) divisible by \(b_0\) and to clear the
remaining poles of \(C\). Both factors of \(G\) have
coprime linear coefficients. The square roots are rational
and integral outside \(S'\), so the fourth coordinate belongs
to the same ring. This proves the first assertion.

For the second assertion use the padded five-variable source
and monic equation for \(w=d t_0\) in the proof of
Theorem~388.2 of~\cite{Full56}. Use the same \(G\) depending on
\(d\) as there, and take
\[
                   M=d\,M_0(e,\mathbf u).
\]
Here \(d=d(e)\ne0\) is integral at every input and does not
decrease the mass. Choose \(c\) large enough for
\cite[(1130)]{Full56} on the digit tuple \((\mathbf u,w)\)
by the monic root bound. Use a second multiplier of the
above type in \((e,\mathbf u,A,B,C)\) as \(\mathcal L\).
Fix \(M\) first and then take the exponent in \(\mathcal L\)
large enough to exceed the height bounds in the conjugate
comparison of Theorem~388.2 of~\cite{Full56}.
The proof of Theorem~388.2 of~\cite{Full56} bounds the height
of the quotient plus signed square roots independently of
\(\mathcal L\) and forces \(w\in L\) by subtraction from
the conjugate relation. Its argument needs only the stated
height bound and \(B\ne0\), the latter valid even over the
field of a proposed root since the two coefficients in
\(G\) are prime to \(d\) and supported outside \(S\).
After this step the two-prime argument applies to the two
points in \(E(L)\). Thus \(\mathbf u,w\) are rational and
integral outside \(S\), and the quotient test gives
\(w/d\in R_S\). Theorem~315.3 of~\cite{Full56} recovers the input.
The converse uses the same scale and lift over \(\Z\)
as before, now imposing \(G(A+w/d)\equiv0\bmod b_0\)
with \(w/d\in\Z\). The resultant leaves exactly
\(\mathbf u,A,B,C,r\), eight witnesses. All arguments in
a proposed solution lie in some finite \(L\subseteq K\),
as required.

\subsection{Effective choice for quadratic fields}

\begin{proof}[Proof of Theorem~\ref{th:fields78}]
Write \(F=\Q(\sqrt D)\) for a squarefree integer \(D\ne0,1\).
Zywina's Theorem~1.2 in~\cite{Zywina78} supplies a rational
elliptic curve whose ranks over both fields are one.
We explain effectivity since an unrestricted rank computation
is unnecessary.

Enumerate nonsingular curves \(y^2=x^3+u x^2+v x\)
with integral \(u,v\), searching in parallel for a nontorsion
rational point and for a rank-zero certificate for the quadratic
twist with coefficients \(D u,D^2 v\).
The first test terminates on any positive-rank curve by
enumerating points and using the Nagell--Lutz theorem after
integral short Weierstrass conversion. For the second, use
the two isogeny descents of~\cite[Section~2.1]{Zywina78}.
For coefficients \(a,b\) of the twist and then of its isogenous
curve \((-2a,a^2-4b)\), the possible classes are represented
by signed squarefree divisors \(m\) of \(b\). Indeed an
abscissa of odd order at a prime outside \(b\) is excluded
by the equation, and the exceptional point \((0,0)\)
gives class \(b\). Retain a class unless local tests rule out
\[
          Y^2=m U^4+aU^2V^2+(b/m)V^4,\qquad (U,V)\ne(0,0).
\]
This is the homogeneous space for the abscissa class, obtained
by putting \(x=m(U/V)^2\), with the two endpoints accounting
for the exceptional classes. A local failure is detectable
by real polynomial inequalities or by enumeration modulo
prime powers with at least one of \(U,V\) a local unit.
Indeed the latter normalisation makes \(Y\) integral, and
compactness detects failure at finite precision.

Stop when the product of the two surviving list sizes is
at most four. The product of the actual two descent image
sizes is \(2^{2+\operatorname{rank} E^{D}(\Q)}\), by the
dual isogeny exact sequence. Thus the test certifies rank
zero. The proof of~\cite[Theorem~1.5, Section~3]{Zywina78}
gives examples in the enumerated family for which both
isogeny Selmer groups of the twist have order two.
In fact these are the two Selmer calculations immediately
preceding and following equation (3.16) there. Rational
model coefficients may be made integral by a square scaling.
Consequently the parallel search terminates. The rational
and anti-invariant parts of the Mordell--Weil group tensored
with \(\Q\) have ranks those of the curve and its twist.
This proves~\eqref{eq:stable78}. Integral short Weierstrass
conversion and the transfer above finish the proof.
\end{proof}

\begin{example}
Take \(F=\Q(\sqrt5)\) and \(S=\{2,5,11\}\), exhibiting
inert, ramified and split primes. For \(E:y^2=x^3-25x\)
the twist by five is isomorphic to \(y^2=x^3-x\).
For the latter the descent lists are contained in
\(\{1,-1\}\) and \(\{1,2\}\), the second by positivity
on \(y^2=x^3+4x\). Thus the twist has rank zero.
The point \(P=(-4,6)\) has infinite order since
\(x(2P)\) has denominator \(144\).
The reduced numerator of \(1/x(4P)\) in absolute value is
\[
        2234116132416=2^6\,3^2\,7^4\,31^2\,41^2 .
\]
Thus \(q_1=7,q_2=31\) can be used simultaneously.
The file \path{checks/check_fields78.py} checks these data,
the two reductions and an integral instance of the quartic.
\end{example}

\begin{corollary}\label{cor:towers78}
Fix a finite set \(S\). A single choice of each polynomial in
Theorem~\ref{th:fields78} works simultaneously over all
unital subrings of \(A_S(K)\), as \(K\) runs through the
unions of the towers produced by iterating
Lemma~395.1 of~\cite{Full56}. The choices of the prescribed
ramification and splitting at the individual steps need not
be determined in advance. If \(37\notin S\) these towers
can in particular be chosen so that every prime in \(S\)
splits completely in every layer.
\end{corollary}

\begin{proof}
Use the curve \(y^2+y=x^3-x\) of that lemma, in the integral
short model \(Y^2=X^3-16X+16\) given by \(X=4x,\ Y=8y+4\).
Its rational rank is one and its group of points does not
change in the towers. Every finite subfield lies in one layer.
All ramification indices in that layer and its subfields
are powers of two, so \(l=3\) works in the totally real
case of the transfer. To impose the last assertion take
\(H=S\setminus\{2\}\) at each step of Lemma~395.1 of~\cite{Full56}
and choose two further odd primes outside \(S\cup\{37\}\)
for \(J\). The lemma already gives splitting at two.
\end{proof}

\section*{Acknowledgements}
The author thanks the contributors to the Goldbach Open Conjecture Platform
and the Zhihu AI4S Community. On a personal note, the author is grateful
to Sowon, Yerin, Eunha, Yuju, SinB and Umji of GFRIEND for eleven years
of companionship through their music.
\end{document}